\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\usepackage[left=24mm,right=24mm,top=24mm,bottom=24mm,headheight=16pt,headsep=7mm]{geometry}
\definecolor{ink}{HTML}{153A4D}
\definecolor{sea}{HTML}{006759}
\definecolor{slate}{HTML}{496572}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={A radical bound of exponent 1.001 for four consecutive integers and four-term Erdos--Woods injectivity},pdfauthor={}]{hyperref}
\makeatletter
\def\ps@radical{%
 \def\@oddhead{\vbox{\color{slate}\small
 \hbox to\textwidth{\textsc{Four consecutive integers}\hfil Preprint \enspace / \enspace 19 December 2026}%
 \vskip 4pt\hrule height .25pt}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\color{slate}\small\thepage\hfil}\let\@evenfoot\@oddfoot
 \def\sectionmark##1{}\def\subsectionmark##1{}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\rad}{\operatorname{rad}}

\newcommand{\head}[1]{\par\medskip\noindent{\color{ink}\bfseries #1}\enspace}
\newcommand{\pagehead}[1]{\clearpage\section{\color{ink}#1}}
\newcommand{\ash}{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/build/main.tex}{pinned source}}
\allowdisplaybreaks

\newcommand{\ii}{\mathrm i}

\begin{document}
\thispagestyle{empty}
\noindent{\color{sea}\small\bfseries NUMBER THEORY\quad / \quad PREPRINT \enspace V2 \hfill 19 DECEMBER 2026}
\par\vspace{6mm}
\noindent{\LARGE\bfseries\color{ink}A radical bound of exponent 1.001 for four\\[3pt]consecutive integers and four-term\\[3pt]Erd\H{o}s--Woods injectivity\par}
\vspace{4mm}
\noindent{\small\textbf{Abstract.} We prove that $\operatorname{rad}(y(y+1)(y+2)(y+3))>y^{1001/1000}$ for every positive integer $y$. This proves the four-term Erd\H{o}s--Woods conjecture in a stronger, one-sided form. If $P(n)$ is the set of prime divisors of $n$, then for every $1\le x<y$ there is an index $i\in\{0,1,2,3\}$ for which $P(y+i)\not\subseteq P(x+i)$. Applying OpenAI's independent-orders spectral height theorem at both real embeddings of $\mathbb{Q}(\sqrt{3})$, we derive six inequalities for the prime exponents in the block. We combine them to bound the search range and force large prime powers within it. Two enumerations over 19 intervals recover the same 255 distinct candidates. Explicit prime divisors exclude each of them.\par}

\section{\color{ink}Result and scope}
Write $P(m)$ for the set of prime divisors of $m\ge1$ and $\rad(m)=\prod_{p\in P(m)}p$. For an integer $y\ge1$ put
\[
 Y_i=y+i\quad(0\le i\le3),\qquad R_4(y)=\rad\big(Y_0Y_1Y_2Y_3\big).
\]
\begin{thm}[Four consecutive integers]\label{main}
Every positive integer $y$ satisfies
\[
                         \boxed{R_4(y)>y^{1001/1000}\ge y.}
\]
Consequently there do not exist $1\le x<y$ with $P(y+i)\subseteq P(x+i)$ for every $0\le i\le3$.
\end{thm}
Indeed, every prime dividing one of $y,y+1,y+2,y+3$ would divide $y-x$. This would give $R_4(y)\mid y-x$ and hence $R_4(y)\le y-x<y$. In particular the map $n\mapsto(P(n),P(n+1),P(n+2),P(n+3))$ is injective on the positive integers. This establishes the four-position analogue of Erd\H{o}s problem \#850 \cite{E}, which asks about three positions.

\head{Proof strategy.}
We apply the independent-orders theorem of OpenAI \cite{ASH} to a degree-twelve cover, using both real embeddings of $\Q(\sqrt3)$. We adapt the local calculations of Ju \cite{Ju} to derive Proposition~\ref{input}. The six inequalities retain the multiplicity of each prime factor. Weighting them together forces a large product of prime powers in any counterexample below the final cutoff and excludes all larger starts. The finite search then reduces each admissible choice of prime powers and positions to at most one integer.

\head{Organization.}
Sections~\ref{finite}--\ref{numbers} describe the finite computation. Sections~\ref{rows}--\ref{witness} prove the reduction from six explicit inequalities. Sections~\ref{spectral}--\ref{fee} derive those inequalities and spell out all costs. Section~\ref{strong} strengthens the exponent and Section~\ref{reproduce} gives the checks.

\pagehead{Truncation and finite coverage}\label{finite}
Let $T=\log y$, with natural logarithms throughout. For each $g\ge3$ define
\[
 D_{g-1}(y)=\prod_{i=0}^3\prod_{p} p^{(v_p(Y_i)-g+1)_+},\qquad
 Q_g(y)=\prod_{i=0}^3\prod_{p}p^{\lfloor v_p(Y_i)/g\rfloor}.
\]
The truncation is performed \emph{separately} on each entry. Two positions cannot both contain $p^g$, since $p^g>3$.

\begin{prop}[Finite computation]\label{finiteclaim}
Use the intervals of Table~\ref{bands}. There are exactly 255 distinct integers $y$ in those intervals for which the corresponding $D_{g-1}(y)>y$. Every one satisfies $R_4(y)>y$.
\end{prop}
The first interval begins at 7. Its level is $g=3$. If $R_4(y)\le y$, then
\[
 D_2(y)=\frac{\prod_iY_i}{\prod_{i,p}p^{\min(v_p(Y_i),2)}}
            \ge\frac{\prod_iY_i}{6R_4(y)^2}>\frac{y^2}{6}>y
                 \qquad(y\ge7).
\]
Indeed 2 occurs in two positions with one valuation exactly 1. Only 3 can also repeat, in which case one of its valuations is 1. The six starts below 7 satisfy the theorem directly. In particular the finite computation alone gives $R_4(y)>y$ through $32{,}767{,}999{,}999{,}997$.

\begin{center}
 \includegraphics[width=.985\linewidth]{bands.pdf}\par
 \smallskip
 \parbox{.965\linewidth}{\small\color{slate}The level applied at each height. The vertical tick at 382 marks the former working cutoff. The finite certificate extends to $\log y>717$, so the argument is independent of that cutoff.}
\end{center}

\head{What the spectral step buys.}
For larger $y$ the proof forces $D_{g-1}(y)>y$ for successively higher $g$. The last interval ends at $2900^{90}-3$. A separate height inequality excludes every larger start. Large exponents allow small prime bases even in this last interval.

\head{Example.}
For $y=125$ the powers $5^3\mid Y_0$ and $2^7\mid Y_3$ give $D_2=160>125$. In this case $5^3$ equals the start. Appending a factor 2 to the root gives modulus $10^3$. The congruences $y\equiv0\bmod125$ and $y\equiv-3\bmod8$ recover 125, and $2\cdot3\cdot5\cdot7=210>125$ excludes it.

\pagehead{One residue per prefix}\label{prefix}
Fix one interval $[L,U]$ with $U=P^g-3$ as in Table~\ref{bands}. Here $P$ is an integer bound, unrelated to the set-valued function $P(m)$.

\begin{lem}\label{extraction}
Suppose $L\le y\le U$ and $D_{g-1}(y)>y$. There is a pair of integers $a,p$ with $2\le a\le P$ and $p$ a prime at most the least prime factor of $a$ such that
\[
       a^g\le y+3,\qquad M=(ap)^g>y,\qquad ap>\lfloor L^{1/g}\rfloor .
\]
The exact prime-power factors of $M$ divide entries $Y_i$ at two or more distinct positions. Every prime $\ell>p$ with $\ell^g\mid Y_i$ divides $a$.
\end{lem}
\begin{proof}
For $e\ge0$, $g\lfloor e/g\rfloor\ge(e-g+1)_+$, whence $Q_g^g\ge D_{g-1}>y$. At least two positions have a prime with exponent at least $g$. If only one did, we would have $D_{g-1}\le(y+3)/2^{g-1}\le y$.

List the prime factors of $Q_g$ in nonincreasing order with repetitions, keeping the position of each. Stop at the first prefix for which the $g$-th power exceeds $y$ \emph{and} at least two positions are represented. Write $p$ for its last factor and $a$ for the preceding product. If the preceding power already exceeded $y$, its factors were all in a single position. In this case $a^g$ divides one integer at most $y+3$. Otherwise $a^g\le y$ directly. The last claim follows by the chosen ordering.
\end{proof}

\head{Reconstruction.}
Enumerate $a$ and the possible final primes $p$ as above, retaining $ap>\lfloor L^{1/g}\rfloor$. Discard $ap$ with only one distinct prime. Write $M=\prod_{\ell}m_\ell$ with $m_\ell=\ell^{g v_\ell(ap)}$. For every nonconstant function $i(\ell)\in\{0,1,2,3\}$ solve
\[
                      y\equiv-i(\ell)\pmod {m_\ell}.
\]
The Chinese remainder theorem gives one residue in $[0,M)$. Keep it only in $[\max(L,a^g-3),U]$. The first implementation, written in C using GMP, enumerates the residues by adding multiples of the CRT idempotents. It has no prefilter for pairs of large primes.

\head{Exact loop bounds.}
Write $\pi_{\min}(a)$ for the least prime factor of $a$. For each $2\le a\le P$ it suffices to use
\[
 \left\lfloor\frac{\lfloor L^{1/g}\rfloor}{a}\right\rfloor < p
                         \le \pi_{\min}(a),\qquad p\ \text{prime}.
\]
The bound includes $p=\pi_{\min}(a)$ when the prime repeats. In this case its old modulus is multiplied by $p^g$ and the site stays fixed. The loop uses one site per \emph{distinct} prime, so the moduli are coprime.

\head{A second count of the assignments.}
For a fixed $a$ let $h_0=\lfloor\lfloor L^{1/g}\rfloor/a\rfloor$, $b=\pi_{\min}(a)$ and $k=|P(a)|$. If $h_0<b$ the total number of assignments is
\[
 (\pi(b-1)-\pi(h_0))(4^{k+1}-4)+\mathbf1_{k>1}(4^k-4),
\]
where $\pi$ is the prime counting function. The first summand uses a new prime, the second repeats $b$. Otherwise there are no assignments. Summing over all bands gives $891{,}179{,}580$, agreeing with the actual loops.

\pagehead{Testing the residue and a second recovery}\label{cf}
For a retained residue $y$ and the current $a,p$, test the truncated product over
\[
           \{\ell:\ell\mid a\}\ \cup\ \{\ell:\ell\text{ prime},\ \ell\le p\}.
\]
Use the actual valuations of $Y_i$, including all powers beyond those prescribed by the prefix. Print $y$ if the restricted product exceeds $y$. Every printed value therefore passes the full truncation test. Conversely, by Lemma~\ref{extraction}, a start passing the full test has at least one prefix on which the restricted and full products agree. This explains why a missing large prime on a different prefix cannot cause a missed solution. Sort and deduplicate the printed outputs.

\head{Independent recovery.}
We also implemented the continued-fraction and lattice ideas in Ju \cite[\S9]{Ju}, adapted to four offsets. The second C implementation uses trial division for the prefix, recovers the valuations afresh, and uses the following two geometric procedures.

Suppose $M=AB$ consists of two coprime prime powers and $AB>6(U+3)$. For a solution $Au=y+i,\ Bv=y+j$ at different sites,
\[
 \left|\frac AB-\frac vu\right|
 =\frac{|i-j|}{Bu}<\frac1{2u^2},\qquad
               2|i-j|u\le\frac{6(U+3)}A<B .
\]
Let $s=\gcd(u,v)$. By Legendre's criterion in its strict form, the reduced fraction $(v/s)/(u/s)$ is a convergent of $A/B$, also when $A/B$ is rational. Indeed a reduced fraction of denominator $d>1$ has a continued-fraction cylinder on each side extending to the mediant with one of its two previous convergents. The corresponding previous denominators are $<d$, so both distances exceed $1/(2d^2)$. For $d=1$ take the nearest integer. The absolute Euclidean remainder associated with this convergent is $r=|i-j|/s\in\{1,2,3\}$. Try every $s$ with $sr\le3$ and every allowed pair of sites. Convergent denominators are nondecreasing, so stop above $(U+3)/A$.

For all other cases we intersect the lattice of pairs $(x,z)$ with $x+iz\equiv0\bmod m_\ell$ successively and read off the slice $z=1$. A basis after some steps is $(D,0),(r,1)$. For a new condition at $i$ take
\[
                t\equiv-(r+i)D^{-1}\pmod{m_\ell},
       \qquad (D,r)\longmapsto (Dm_\ell,r+Dt)
\]
with $0\le t<m_\ell$. This keeps the second coordinate of the second basis vector equal to one. The resulting representative is already in $[0,M)$. No modular prefilter is used in either recovery.

\head{Implementation details.}
For primes below the last factor, let $w$ be the largest power of the prime that divides $\ell^g$ and fits in an unsigned 32-bit word. This gives $w>3$ in these ranges. If any site is divisible by $\ell^g$, its index must be the least nonnegative residue of $-y$ modulo $w$. The full test still uses arbitrary-precision integers. All interval endpoints and the comparison with $y$ are exact. The diagnostic checksum alone uses wraparound arithmetic.

\pagehead{Coverage table and exceptional starts}\label{numbers}
The first interval starts at $L=7$. For each row $U=P^g-3$ and the next row starts at $U+1$. The column $T_*$ rounds the necessary lower cutoff for using the truncation argument \emph{up}. The next column rounds $\log L$ \emph{down}. $\log U$ is indicative only. The checks use the exact integer endpoints.

\begin{table}[h!]
\centering\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.065}
\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$g$ & $P$ & $T_*$ & $\log L$ & $\log U$ & Records & Hits & Distinct\\\midrule
3 & 32000 & -- & 1.94 & 31.12 & 2,808,305 & 412 & 237 \\
4 & 20000 & 26.05 & 31.12 & 39.61 & 1,474,265 & 25 & 18 \\
5 & 40000 & 38.83 & 39.61 & 52.98 & 3,458,841 & 0 & 0 \\
6 & 44000 & 51.72 & 52.98 & 64.15 & 3,537,554 & 0 & 0 \\
7 & 52000 & 63.08 & 64.15 & 76.01 & 4,121,275 & 0 & 0 \\
8 & 37000 & 74.77 & 76.01 & 84.15 & 2,184,786 & 0 & 0 \\
9 & 24000 & 83.03 & 84.14 & 90.77 & 1,062,744 & 0 & 0 \\
10 & 23000 & 88.73 & 90.77 & 100.43 & 1,162,753 & 0 & 0 \\
13 & 10000 & 97.82 & 100.43 & 119.73 & 494,485 & 0 & 0 \\
15 & 24000 & 116.67 & 119.73 & 151.29 & 1,564,813 & 0 & 0 \\
18 & 18000 & 147.24 & 151.28 & 176.37 & 963,346 & 0 & 0 \\
21 & 18000 & 173.55 & 176.36 & 205.76 & 955,388 & 0 & 0 \\
25 & 12000 & 201.44 & 205.76 & 234.82 & 533,981 & 0 & 0 \\
30 & 9000 & 231.49 & 234.81 & 273.15 & 387,676 & 0 & 0 \\
36 & 5000 & 265.76 & 273.14 & 306.62 & 160,166 & 0 & 0 \\
42 & 5000 & 297.34 & 306.61 & 357.72 & 181,170 & 0 & 0 \\
50 & 3100 & 346.17 & 357.72 & 401.96 & 85,191 & 0 & 0 \\
65 & 1500 & 392.56 & 401.95 & 475.36 & 37,963 & 0 & 0 \\
90 & 2900 & 447.51 & 475.35 & 717.52 & 110,665 & 0 & 0 \\
\midrule
\multicolumn{5}{l}{Total} & 25,285,367 & 437 & 255\\
\bottomrule
\end{tabular}
\caption{Recoveries within the interval, before and after the truncated-product test. The same start can be recovered from several prefixes.}\label{bands}
\end{table}

\head{Counts.}
Both methods visit 68,230,449 prefix pairs. The audit makes 67,296,444 calls to continued fractions. Counts within each interval, checksums of the recovered starts and final primes, and the complete multiset of hits agree. In particular there are no hits for $g\ge5$ in Table~\ref{bands}. Agreement is a cross-check. The coverage argument uses the individual procedures in Sections~\ref{prefix}--\ref{cf}.

\head{Prime witnesses.}
For each of the 255 hits, \texttt{witnesses.tsv} lists distinct primes whose product exceeds $y$. Each divides at least one of the four entries. The verifier uses trial division through 5000 and recursively checks the larger primes in \texttt{primes.tsv}. For each such $p$ it verifies a factorization of $p-1$ into previously certified primes and an $a$ with
\[
 a^{p-1}\equiv1\pmod p,\qquad
 a^{(p-1)/\ell}\not\equiv1\pmod p\quad(\ell\mid p-1,\ \ell\text{ prime}).
\]
Thus $a$ has order $p-1$ modulo $p$, implying $\varphi(p)\ge p-1$ and hence primality. This completes the finite computation of Proposition~\ref{finiteclaim}.

\pagehead{Six spectral inequalities}\label{rows}
We state the six inequalities in the form used in the finite reduction. Sections~\ref{spectral}--\ref{fee} derive them. Use the following six rational numbers $t=a/b$ in lowest terms with $b>0$ and put $Z=b-a$.
\[
 \frac3{Y_3},\quad-\frac3{Y_0},\quad
 \frac1{Y_1^2},\quad-\frac1{Y_1^2-1},\quad
 \frac1{Y_2^2},\quad-\frac1{Y_2^2-1}.
\]
We use $Y_j^2-1=Y_{j-1}Y_{j+1}$ for $j=1,2$. Let $\kappa=(1,1,2,2,2,2)$. Then $\log b\ge\kappa_j T$ on row $j$ except for a possible loss $\log3$ on the first two rows when $3\mid y$. Rows are numbered starting at 1.

Write $e_{pi}=v_p(Y_i)$. The local losses at $p\ge5$ are described by a measured loss $L_e$ for $p^e\parallel Z$ and an unmeasured loss $V_e$ for $p^e\parallel |ab|$. Set $L_0=V_0=0$. For $e\ge1$ put
\[
 A(e)=
 \begin{pmatrix}
 L_e&0&0&V_e\\
 V_e&0&0&L_e\\
 L_e&V_{2e}&L_e&0\\
 V_e&L_{2e}&V_e&0\\
 0&L_e&V_{2e}&L_e\\
 0&V_e&L_{2e}&V_e
 \end{pmatrix}.
\]
Let $A_i(e)$ denote column $i$, $0\le i\le3$, and $B_i$ the column obtained by replacing each $L$ by 1 and each $V$ by 0. Let $W_2,W_3$ be the six-vectors of small-prime costs from Sections~\ref{wild}--\ref{common}. Multiply each local cost by $\log p$. For $3\mid y$, add $H\log3$ on the first two rows of $W_3$ to account for the reduced denominator. In those two rows the respective measured valuations are $e_{30}-1$ and $e_{33}-1$, and the corresponding unmeasured valuations are $e_{33}-1$ and $e_{30}-1$.

\begin{prop}[Weighted spectral inequalities]\label{input}
For a profile from Table~\ref{profiles} suppose $\log b\ge28$ and $|t|\le2^{-b_*}$ on every row. With the constants $H,K,J$ specified below and any nonnegative six-vector $u$, we have
\begin{align}
 H(u\cdot\kappa)T &\le K\sum_j u_j+J\max_i(u\cdot B_i)+u\cdot(W_2+W_3)\notag\\
 &\quad+\sum_{i=0}^3\sum_{\substack{p\mid Y_i\\p\ge5}} (u\cdot A_i(e_{pi}))\log p .\label{inputrow}
\end{align}
The entries of $A(e)$ are nonincreasing on the positive integers.
\end{prop}
A prime $p\ge5$ divides at most one $Y_i$. This gives the maximum over $i$ in the term with $J$ and is also what allows the full price of a new prime to be paid only once in the next argument.

\pagehead{Forcing a large truncated product}\label{dual}
Assume $R_4(y)\le y$. Then
\begin{equation}\label{rad}
 \sum_{i=0}^3\sum_{p\mid Y_i,\ p\ge5}\log p=\log R_4(y)-\log6\le T-\log6 .
\end{equation}
Fix $g\ge4$, write $r=g-1$, and suppose $D_r(y)\le y$. For each position put $d_i=\sum_p(e_{pi}-r)_+\log p$, so $\sum_i d_i\le T$. Choose nonnegative $\theta_i$ and set
\[
 \lambda=\max_{\substack{0\le i\le3\\1\le e\le r}}
              (u\cdot A_i(e)+e\theta_i),\qquad \beta=\max_i\theta_i .
\]
By monotonicity this gives the useful bound
\[
             u\cdot A_i(e)\le\lambda-\theta_i\min(e,r)
                        \quad\text{for all }e\ge1.
\]
Inserting this into \eqref{inputrow} and using \eqref{rad}, the last sum is at most
\[
 \lambda(T-\log6)-\sum_i\theta_i\log Y_i+\beta T+
 \sum_{p=2,3}\sum_i\theta_i\min(e_{pi},r)\log p.
\]
Here we used $\sum_p\min(e_{pi},r)\log p=\log Y_i-d_i$. Consequently, with the maxima below taken over the small-prime patterns in Section~\ref{reproduce},
\begin{align}
 \sigma&=H(u\cdot\kappa)-\lambda+\sum_i\theta_i-\beta, \notag\\
 C_*&=K\sum_j u_j+J\max_i(u\cdot B_i)-\lambda\log6\notag\\
 &\hspace{1.75em}+\sum_{p=2,3}\max\left(u\cdot W_p+\sum_i\theta_i\min(e_{pi},r)\log p\right),\notag\\
 \sigma T&\le C_* .\label{cut}
\end{align}

\head{Finite intervals.}
For each $g\ge4$ in Table~\ref{bands}, the certificate verifies $\sigma>0$ and $C_*/\sigma<\log L$ with the integers on the next page. Thus $D_{g-1}(y)>y$, contradicting Proposition~\ref{finiteclaim} under our assumption on $R_4$.

\head{Infinite range.}
For the tail choose $\theta=0$ and $r=1$. The same argument gives \eqref{cut} without any assumption on $D_r$, since every term involving $d_i$ vanishes. The tail witness gives $T<689.523$, whereas $y\ge2900^{90}-2$ implies $T>717.52$. Together with the elementary first interval this proves $R_4(y)>y$ from Proposition~\ref{input}. Section~\ref{strong} strengthens the exponent.

\pagehead{Integer witnesses}\label{witness}
Use $u=(a,a,b,c,b,c)$ and $\theta=(d,f,f,d)$. Each row below may be divided by any common positive scale. No linear programming software is needed to check the choices.
\begin{center}
\small\setlength{\tabcolsep}{4.6pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$g$ & $N$ & $a$ & $b$ & $c$ & $d$ & $f$\\\midrule
4 & 8 & 0 & 10705403 & 0 & 1146066 & 800983 \\
5 & 8 & 4463267 & 11905260 & 0 & 784720 & 784720 \\
6 & 8 & 7545255 & 14238805 & 0 & 720917 & 850708 \\
7 & 8 & 9220120 & 17192924 & 0 & 760819 & 952711 \\
8 & 16 & 11454135 & 22725388 & 0 & 568820 & 693407 \\
9 & 16 & 12155354 & 13482764 & 14376426 & 576581 & 653038 \\
10 & 16 & 12101714 & 3804218 & 27151681 & 576558 & 615656 \\
13 & 16 & 12656479 & 0 & 34085047 & 589324 & 584281 \\
15 & 16 & 15356228 & 0 & 41335652 & 607215 & 602721 \\
18 & 16 & 19733838 & 0 & 53096263 & 636449 & 632532 \\
21 & 32 & 28798148 & 0 & 66264417 & 418619 & 416824 \\
25 & 32 & 33542121 & 0 & 77169115 & 404782 & 403329 \\
30 & 32 & 39052893 & 0 & 89838225 & 388779 & 387619 \\
36 & 32 & 45120925 & 0 & 103789930 & 371214 & 370294 \\
42 & 32 & 50667383 & 0 & 116543333 & 355194 & 354441 \\
50 & 50 & 63415623 & 24073747 & 113953026 & 253221 & 253668 \\
65 & 50 & 71777606 & 49647625 & 106969063 & 219124 & 219868 \\
90 & 50 & 81800072 & 57190021 & 121315467 & 179928 & 180373 \\
Tail & 50 & 127967392 & 80530970 & 198579992 & 0 & 0 \\
\bottomrule\end{tabular}
\end{center}

\begin{table}[h!]
\centering\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$N$ & $D$ & $w$ & $b_*$ & $H$ & $G$ & $K$ & $J$\\\midrule
8 &4&2.75&36& .054193& .321165& .602693& .048628\\
16&8&2&72& .040150& .352150& .583109& .080287\\
32&16&1.25&72& .025911& .387558& .576520& .110121\\
50&25&.90&72& .019067& .414725& .574423& .133845\\
\bottomrule\end{tabular}
\caption{Profile parameters and approximate constants. Only the directed bounds in the certificate are used for the inequalities.}\label{profiles}
\end{table}

\head{Margins.}
The certificate checks $\log L>28+\log3$ and $\log L-\log3>b_*\log2$ on the relevant intervals, including the tail. Since $|t|\le3/y$ and $b\ge y/3$, these imply both hypotheses of Proposition~\ref{input}. The smallest clearance $\log L-C_*/\sigma$ in the finite spectral rows exceeds $0.78$. The proof uses exact directed bounds.

\head{Relation to earlier work.}
The five-position argument of \cite{Five} uses the cubic $abc$ inequality. The obstruction of \cite{Barr} concerns combinations of identities with uniform radical exponents. Our inequalities keep the multiplicities before taking a nonnegative combination. Ju's local tests and exponent search \cite{Ju} are the starting point for this approach.

\pagehead{The spectral comparison used here}\label{spectral}
We specify the input to our argument to allow the reduction and the finite search to be reviewed separately. Take $F=\Q(\sqrt3)$ and $E=\Q(\zeta,U)$ for the quantities of Section~\ref{marks}. This is the splitting field of $X^{12}-t$ and contains $\ii$, hence is finite Galois and totally imaginary. At $v\mid p$ write $v(p)=1$ and $n_v=[E_v:\Q_p]/[E:\Q]$. Use conjugation-compatible determinant-one Hermitian norms at infinity and the corresponding height
\[
 \mathsf h([x])=\frac1{[E:\Q]}\sum_{\tau}\log\|\tau x\|_\tau
                    -\sum_{p,v\mid p} n_v\min_j v(x_j)\log p .
\]
At each finite place prescribe a flag line $\alpha_v$ over $F$ and a weight $w_v\log p\ge0$ with finite support. Let $\sigma$ range over the two embeddings of $F$. At frequency $z$ let $j_\sigma(z)$ be an order and $P_\sigma(z)$ an evaluated line. The data are piecewise constant and supported on finitely many bounded intervals away from zero. Write $d\mu=dz/z^2$.

\head{Input from \cite[Theorem 10.2 and Lemma 10.3]{ASH}.}
For $\rho\in\operatorname{Gal}(E/\Q)$ use order $j_{\rho|_F}$ and marking $\Lambda_\rho=\rho^{-1}P_{\rho|_F}$. The mass of a line is its flag weight summed with $n_v$ plus its order integral averaged over $\rho$. Assume that no line has more than half the total mass. Since each complex conjugation fixes $F$, take the order itself as the envelope. Group equal marks within each band at each automorphism. The coefficient-field formula applies since the order and evaluated line depend only on $\rho|_F$. At a fixed rational prime, two slots $(\sigma,s)$ and $(\sigma',s')$ use a common component precisely when they induce the same place of $F$ and their residue maps after applying $\operatorname{Fr}^{-s}$ and $\operatorname{Fr}^{-s'}$ coincide. Here $\operatorname{Fr}$ denotes arithmetic Frobenius. This criterion will be used both in the local lower bounds and in the contact cost.

Multiply the comparison by 2 and move the scalar contacts and the different to the right. In our data the heights of $\Lambda_\rho$ agree above each $\sigma$. In units of $\log p$ the resulting comparison is
\begin{equation}\label{spec}
 \sum_{p,v\mid p}n_v\bigl(\mathcal V_v-2w_v\mathsf h(\alpha_v)\bigr)\log p
 \le \sum_\sigma\int j_\sigma\,\mathsf h(\Lambda_\rho)d\mu+\Phi .
\end{equation}
Here $\mathcal V_v$ is the sum of both embeddings' local layer contributions in the relative frame of \cite[\S10.2]{ASH}, before fees. The gain in that frame is $(\mathcal V_v-C_v^F/2-\sum_\sigma\delta_{v,\sigma}\int j_\sigma^2\,d\mu/4)/2$, in units of $\log p$. Section~\ref{fee} gives $\Phi$. The same-sign interaction is within one automorphism, and a reflected pair has the same restriction to $F$. Thus the archimedean terms add separately for the two embeddings. The finite contacts between embeddings must still be included.

\head{Normalization.}
If $n=[E:\Q]$, the two terms from archimedean heights in \eqref{spec} each come from $n/2$ equal summands in $(2/n)\sum_\rho$. The archimedean quadratic form has coefficient $1/n$ after the same multiplication. On the finite side the coefficient-field identity replaces $n$ orders by two orders \emph{before} summing the local gains. The resulting finite factor of $1/2$ in the gain cancels the multiplication by 2. In particular the global flag term is paid twice, once for each column.

\pagehead{Flags and auxiliary marks}\label{marks}
Set $\zeta=\exp(\pi\ii/6)$, $U^{12}=t$, and index the embeddings by $k=1,5$, choosing extensions taking $\zeta$ to $\zeta^k$. Put
\[
 Q_k=\begin{pmatrix}1&\zeta^k\\1&\zeta^{-k}\end{pmatrix},
 \qquad \alpha_\omega=[(\omega,1)Q_1]\quad(\omega^{12}=1).
\]
The flag is fixed projectively by complex conjugation, so is over $F$. Its two images are $[(\omega^k,1)Q_k]$. The opposite lift interchanges the two split coordinates and gives the same flag. The determinants are units, and $F(\ii)/F$ is unramified at finite places since $\zeta$ satisfies $X^2-\sqrt3 X+1=0$ of discriminant $-1$. Use $\|x(\tau Q_1)^{-1}\|_2$ at infinity. The Gram matrix is real and depends only on $\tau|_F$. Each flag has height $(\log2)/2$.

On column $k$ take $0\le i\le N$ for $k=1$ or $0\le i\le D$ for $k=5$. Use the band
\[
 [12i+k,12i+12-k),\qquad C_i=2i+1,\quad c_i=6 C_i .
\]
Its order is one except on $[6-w,6+w)$ of the first column's initial band, where it is two. The $i$-th evaluated mark is represented by
\[
       (U^k P_{ki}(t),P^*_{ki}(t))Q_k,\qquad
        P^*_{ki}(T)=T^i P_{ki}(1/T).
\]
For $P_{ki}(T)=\sum_{r=0}^i p_r T^r$, take positive primitive integer coefficients satisfying
\[
 \frac{p_{r+1}}{p_r}=\frac{(i-r)(12(i-r)-k)}{(r+1)(12(r+1)+k)} .
\]
For $i=0$, $P_{k0}=1$. The certificate expands the integer polynomials at 1, checking
\begin{equation}\label{pad}
 (X-1)^{C_i}\mid F_{ki}(X):=X^k P_{ki}(X^{12})-P^*_{ki}(X^{12}).
\end{equation}
If the two polynomials had a common factor, divide it out, calling the results $P,Q$. It does not vanish at 1. The derivative of $X^kP(X^{12})/Q(X^{12})$ then forces $kPQ+12T(P'Q-PQ')$ to vanish to order at least $2i$ at 1. Its degree is at most $2i-2$ and its constant coefficient is nonzero. This proves that all marks are defined.

\head{Why the columns are different.}
The two embeddings of $F$ take $\sqrt3$ to $\sqrt3$ and $-\sqrt3$. Since $\sqrt3=\zeta+\zeta^{-1}$, their lifts have exponents $\pm1$ and $\pm5$ modulo 12. The lines used for stability are pulled back by $\rho^{-1}$, while the actual rows above are the ones inserted into the evaluation map. The powers $U$ and $U^5$ in these rows are chosen independently. Replacing $U^5$ by an arbitrary conjugate of $U$ would change the contact calculation.

\pagehead{Heights and choice of weights}\label{height}
For $p^e\parallel Z$ choose the following $h$, and put $w_v=h/6$ at every place above $p$.
\[
 h=\begin{cases}
 e &p\ge5,\\
 e-3 &p=2,\ e\ge4,\\
 e-3/2 &p=3,\ e\ge2,\\
 0 &\text{otherwise}.
 \end{cases}
\]
All other weights vanish. When $h>0$, choose $\omega$ so that $U/\omega$ is the principal twelfth root of $t$. Its distance from 1 has valuation $e$ for $p\ge5$, $e-2$ at 2 and $e-1$ at 3. This follows from Hensel lifting for $p\ge5$ and from the local logarithm on $1+4\Z_2$ or $1+3\Z_3$ in the other cases. Use $\alpha_\omega$ as flag. The determinant of the marked row with the corresponding flag is, up to a unit, $F_{ki}(U/\omega)$. In particular the same flag can be used at both embeddings.

\head{Stability.}
The flag mass is at least $(\log b-.01-3\log2-\tfrac32\log3)/6$. A fixed flag has mass at most $(\log b/12+\log2)/6$ by the product formula for $U-\omega\ne0$. At the infinite places its absolute value is at most 2, and its negative valuations cost at most $(\log b)/12$. With $M=\sum_k\int j_k\,d\mu$ the mark mass is $M/2$. The certificate checks
\[
        28\cdot5/6>.01+5\log2+\tfrac32\log3+3M .
\]
This suffices even if all marks lie on a single flag line.

\head{Scaling.}
At $v(t)<0$ multiply the row by $U^{-(12i+k)}$, thus replacing $U$ by $U^{-1}$ and exchanging the two split coordinates. Move all remaining common finite factors of the integral rows from the height side to the local side. A row scalar of valuation $s$ adds $js$ to the $j$-layer sum, as vanishing on the earlier layers is unchanged and the first nonzero value is multiplied by the scalar. The finite denominator charge becomes $d\log b$ where $d=\sum_k\int j_k(i+k/12)d\mu$. Pulling a mark back by $\rho^{-1}$ preserves the total finite height. At infinity it gives the split coordinates up to exchange, because $\rho^{-1}Q_k$ is $Q_1$ up to row exchange.

\head{The two finite corrections.}
For the row $r$ on band $ki$, put $m_v=\min_j v(r_j)$ and let $s_v$ be the corresponding minimum after scaling at poles. Then
\[
 m_v=s_v-(i+k/12)v_p(b),\qquad
       -\sum_{p,v\mid p} n_v m_v\log p
        =(i+k/12)\log b-\sum_{p,v\mid p}n_vs_v\log p.
\]
The last sum moves to the left of \eqref{spec}. The equality uses $v(U)=-v_p(b)/12$ at a pole. Reindexing places by $\rho$ does not affect either sum. This is why all later gains apply to the integral row itself.

\pagehead{Local calculus for two layers}\label{local}
We record the precise local rules used from \cite[\S\S2,10]{ASH} and \cite[\S4]{Ju}. At a slot $z=p^s u$, $1\le u<p$, the evaluation on the coefficient ring is $\theta_{\sigma,s}(a\otimes b)=\theta(\varphi^s a)\sigma(b)$, with the local embedding understood. Its kernel on the relevant component is generated by the local parameter $\eta$. The column is read first by evaluation and, on the kernel of that reading, by dividing the lifted output by $\eta$ and evaluating again. The pivot is the least valuation of a nonzero reading on the preceding kernel. Contributions carry the factor $p^{-s}$ at $u$, which gives $d\mu(z)$ after change of variables.

\head{Isolated readings.}
In flag coordinates suppose the integral row is $(1,r)$ up to a unit. Write $x=zw_v$, $c=v(r)$ and $\partial r=\theta((\widetilde r-\langle r\rangle)/\eta)$ after transporting the slot to its basic component. Here $\widetilde r$ is the algebraic lift and the brackets denote a compatible multiplicative lift. If $v(\partial r)\ge b_1$ with $b_1\le c$, the isolated first pivot and a lower bound for the sum of the first two are
\[
      I_1=\min(x/2,c-x/2),\qquad I_2\ge\min(x,b_1,2c-x).
\]
To see this, put $q=x/2$. If $x\le c$, the first pivot has valuation $q$. On the first kernel use the columns of
\[
 \begin{pmatrix}\eta&-T_{-x}\langle r\rangle\\0&1\end{pmatrix},
\]
where $T_a$ is the compatible bracket of valuation $a$. The second entry of the top row is integral since $c\ge x$. After division by $\eta$ the next pivot is $\min(q,v(\partial r)-q)$. If $x>c$, exchange the columns and divide by the lifted $r$. Apply the same formula at $-x$ to $1/r$, with derivative valuation $v(\partial r)-2c$, then add back $2c$. This is the two-layer calculation of \cite[Lemma 2.4]{ASH}, in the local frame of \cite[\S4]{Ju}. In particular at zero weight the two-layer loss is at most $(-b_1)_+$.

The only second-order band here uses the initial mark with $k=1$. If $h>0$ the coordinate relative to the flag has valuation $c=v(U/\omega-1)$ and is a rational principal-unit difference times a unit unramified over the local base. To see this, complete the primitive flag to a local integral basis. The transverse coordinate is a unit times $U/\omega-1$ and the longitudinal coordinate is a unit. With $\delta=0$ at ordinary primes, $1$ at 2 and $1/2$ at 3, we may take $b_1=c-1+\delta$. In fact $\xi=p-\langle p\rangle=\eta Z_1$ with $v(\theta Z_1)=\delta$, and expansion of $p^c$ times an unramified unit gives the bound. The values of $\delta$ are the normalized different exponents of $F$.

\head{Why the generators matter.}
For $p=2,3$ one may take the relative parameter $\eta=\pi-\langle\pi\rangle$ with $\pi=1+\sqrt3,\sqrt3$, respectively. Substituting $\langle\pi\rangle=\pi-\eta$ into the Eisenstein polynomial of $\pi$ gives the valuation of the linear coefficient relating $\xi$ and $\eta$. This accounts for the improvement by $\delta$ in the preceding bound. The isolated calculation uses integral changes of basis over the unramified extension of the local base. Such changes lift integrally, so they preserve the isolated lattice. No comparison of different slots is made in that basis at 2 or 3.

\pagehead{Ordinary prime losses and small primes}\label{wild}
Write $q_i(z)=\min(z/12,C_i-z/12)$ and $m=1/(6-w)-1/(6+w)$ for the measure of the band of order two. Our reference contribution at a measured place is $j_k h q_i$. At $p\ge5$ and $p^e\parallel Z$ the main order-two loss is
\[
  L_e=\int_{6-w}^{6+w}\big(1-e|z/6-1|\big)_+\,d\mu .
\]
Indeed the difference between $2e q_0$ and $\min(2e q_0,e-1)$ has this form. The other measured bands have order one, with the required depth by \eqref{pad}. When $p=2,3$ and $h>0$, $c-1+\delta\ge h$. There is then no second-layer loss in the main band.

\head{Zero weight.}
At zero weight we may use the split basis in the isolated calculation. The matrix $Q_1$ and its inverse have integral lifts over the unramified extension. Put $V=U$ or $U^{-1}$ so that $V$ is integral. For $V^n=p^b v_0$, with $v_0$ a unit unramified over $\Q_p$, the first-order root estimate of \cite[\S4]{Ju} gives
\begin{equation}\label{root}
 v(\partial V)\ge v(V)+\delta-\mathbf1_{b>0}-v_p(n).
\end{equation}
For clarity, in the expansion modulo $\eta^2$, the logarithmic first coefficient of the unramified unit contributes at least $\delta$ since its lift is integral over the unramified coefficient ring with parameter $\xi$. The factor $p^b$ contributes at least $\delta-1$ if present. Extracting the root divides the logarithmic coefficient by $n$ and converting back adds $v(V)$. This gives \eqref{root}. More explicitly, to first order in $\eta$ one expands
\[
 \frac{\widetilde{V^n}}{\langle V^n\rangle}
 =
 \left(1+\frac{\xi}{\langle p\rangle}\right)^b
                    \frac{\widetilde{v_0}}{\langle v_0\rangle}.
\]
The brackets may be chosen compatibly with the power, and the discrepancy in the last factor is divisible by $\xi$. This calculation takes place in the rationalized thickening, with valuation bounds imposed only after evaluation. At $p\ge5$, $p^e\parallel ab$, \eqref{root} yields
\[
                        V_e=m(1-e/12)_+ .
\]
Ordinary primes outside $abZ$ have no loss. Both $L_e$ and $V_e$ decrease weakly for $e\ge1$.

\head{Unmeasured small primes.}
If $f=v_p(|ab|)>0$, the loss in units of $\log p$ is $m(b_0-f/12)_+$. At 3 take $b_0=3/2$. At 2 take $b_0=2$, except on $t=1/Y_j^2$, where $U^6=\pm1/Y_j$ allows $b_0=1$. If $p\nmid abZ$, the only remaining small prime is 3 and $m/2$ suffices.

\pagehead{Common factors at measured small primes}\label{common}
For a marked band write $P=P_{ki}$ and $P^{[j]}(1)=[X^j]P(1+X)$. At $p^e\parallel Z$ define
\[
 s_{ki,p}(e)=\min_{0\le j\le i}\{\min(v_p(P^{[j]}(1)),v_p((P^*)^{[j]}(1)))+ej\}.
\]
It bounds below the common valuation of the split row. For $i=0$ it is zero. Put $d_j=[X^{C_i+j}]F_{ki}(1+X)$, let $b_2=2,b_3=1$, and form
\[
 D_{ki,p}=\min\big((i+2)b_p,\ \min_{0\le j\le i+1}(v_p(d_j)+j b_p)\big).
\]
All further coefficients are integral. When $h>0$, the non-flag coordinate has valuation at least $C_i c+D_{ki,p}$, with $c=e-2$ at 2 and $c=e-1$ at 3. Thus we may extract the common powers
\[
 s^+_{ki,2}=\min(s_{ki,2}(4),2i+D_{ki,2}),\qquad
 s^+_{ki,3}=\min(s_{ki,3}(2),i+D_{ki,3}).
\]
After extraction, contact is still at least $C_i h$ (in fact at least $C_i h+1$ or $C_i h+1/2$ respectively). Indeed the excess before extraction is at least $C_i+D_{ki,2}$ at 2 and $C_i/2+D_{ki,3}$ at 3. This is sufficient on every order-one band. The order-two band is primitive and was handled separately. Write $S_p(e),S_p^+$ for the sums of these common powers weighted by $\int j_k\,d\mu$ on each band.

Define $G=\sum_k\int j_k q_i\,d\mu-(\log2)/6$ and $H=G-d$. Relative to the target $Ge$, the losses including the small-prime weight reduction are bounded by
\[
\begin{array}{c|c|l}
p & e &\text{cost in units of }\log p\\\hline
2&1&G+m-S_2(1)\\
2&2&2G-S_2(2)\\
2&3&3G-S_2(3)\\
2&\ge4&3G-S_2^+\\
3&1&G+m/2-S_3(1)\\
3&\ge2&3G/2-S_3^+
\end{array}
\]
For $e=2,3$ at 2, $t\equiv1\bmod4$, hence $\sqrt t$ belongs to an unramified extension of $\Q_2$ by the integral equation for $(1-\sqrt t)/2$. Apply \eqref{root} with $n=6$ to get a nonnegative first coefficient. For $e=1$ use $n=12$. No shared-column gain at 2 or 3 is used.

\pagehead{Shared columns at ordinary primes}\label{frob}
This is the additional gain beyond the isolated estimates. We adapt the Frobenius comparison of \cite[\S5]{Ju} to the two embeddings. Only order-one slots receive an extra gain, and the low slot is always an initial mark.

For $p\ge5$ and $q=p^s$ with $s\ge1$, take high column $k$ in band $i$ at $z$ and low column $l$ at $z/q\in[l,12-l)$. Require $lq\equiv\epsilon k\pmod{12}$ with $\epsilon=\pm1$. The two slots lie on the same component in the coefficient-field description of \cite[\S10.2]{ASH}. In fact the residue embedding of the high slot is the Frobenius shift of that of the low slot. The certificate requires the Laurent polynomial congruence
\begin{equation}\label{froblaw}
 X^k P_{ki}(X^{12})\equiv
                X^{\epsilon lq}P^*_{ki}(X^{12})\pmod p .
\end{equation}
If $\epsilon=1$, the high integral row modulo $p$ is an integral multiple of the coordinatewise $q$-th power of the low row. For $\epsilon=-1$, Frobenius exchanges the rows of $Q_k$ and the congruence after multiplication by $X^{lq}$ gives the same conclusion. The integral representation at a pole uses $U^{-1}$ with both coordinates exchanged, so the same test works there. A high slot in the first column's initial band is impossible since $q\ge11$ for $l=1,k=1$ and $lq\ge25$ for $l=5$.

\head{Zero weight.}
Read the low first layer before the high one. At zero weight use the identity basis. On their common component the high evaluation of an integral input modulo $p$ is the $q$-th power of its low evaluation, by the leading Witt coordinate and the residue embedding condition. Thus \eqref{froblaw} gives a gain of at least 1 on the high integral row, even when it is nonprimitive.

\head{Positive weight.}
Here also require $q>C_i$. At $X=1$ the reduction of $F_{ki}(X)$ has order at least $q$ since $X^{\epsilon lq}-1$ does. Together with \eqref{pad} this gives non-flag depth at least $C_i e+1$ at the high slot. Put $x'=ze/6$. The low first kernel forces the unshifted first input to have valuation at least $e-x'/q$ at the low evaluation because the low longitudinal coordinate is a unit.

Here the transverse valuation of the low mark is at least $e$. Its flag is the image of the same $\alpha_\omega$ used at the high slot, with the embedding appropriate to that slot. The two evaluated mark lines need not be equal. The constraint is imposed on the common input in the relative coefficient ring, before evaluation.

\head{Example at the inert prime 5.}
Take $q=5$, $l=1$, $k=5$, $i=0$. For $5\le z<7$ the low frequency is in $[1,7/5)$. The two residue maps differ by Frobenius and \eqref{froblaw} is the equality $X^5=X^5$. At positive weight, $v((U/\omega)^5-1)\ge e+1$ by the binomial expansion. Also $5>C_0=1$. The two cases therefore both gain at least
\[
               (1/5-1/7)\log 5
\]
after integration. The union rule on the next page counts this interval once in each applicable estimate, even if there are several possible predecessors.

\pagehead{Finishing the comparison}\label{complete}
For clarity, an integral input $c$ on a common component at $p\ge5$ satisfies
\[
                  \theta_{\rm high}(c)\equiv
                          \theta_{\rm low}(c)^q\pmod {p}.
\]
To check it on a tensor, the Witt coordinate gives this relation on the first factor and the shift of the residue embedding gives it on the coefficient factor. It extends to sums in characteristic $p$. Here $p$ is unramified in $F$, which is essential for the full unit of precision. Taking valuations shows that a lower bound $b$ at the low evaluation gives a lower bound $\min(1,qb)$ at the high evaluation.

Returning to the positive-weight case, the same unshifted coordinate has valuation at least $\min(1,qe-x')$. Thus the two terms in the first reading are bounded below by
\[
       x'/2+\min(1,qe-x'),\qquad C_i e+1-x'/2 .
\]
Both are at least $1+\min(x'/2,C_i e-x'/2)$ since $qe\ge C_i e+1$. These arguments are first made for shifts in the value group, then extended by continuity. Reading the slots in increasing frequency allows every lower-frequency kernel used above. Additional constraints only raise isolated minima. In particular there is no addition of a first-layer gain to a multi-layer estimate of the high slot.

\head{Counting a gain once.}
For fixed $p,k,i$ take the union of the high-frequency intervals satisfying \eqref{froblaw} and the overlap conditions. Weight its $\mu$-measure by $\log p$. Sum over $p,k,i$ to get $J_0$. Form $J_+$ in the same way with the extra requirement $q>C_i$. Only prime powers $q<12N+11$ can contribute. The program evaluates the two sums with the same lower bound on each $\log p$. It first deducts $J_0$ in each row. For each $p$ that is measured, the corresponding difference has to be added back. Since $p\ge5$ occurs at only one position, its coefficient in the weighted sum is at most $\max_i(u\cdot B_i)$. This yields the term with $J=J_0-J_+$, rounded up.

\head{Collecting all places.}
For the archimedean height contribution take
\[
 A_\infty=\sum_{k,i} \left(\int_{\text{band }ki}j_k\,d\mu\right)
 \frac12\log\left((p_i+\varepsilon P_{ki}(1))^2+
       2^{-b_*/6}(p_0+\varepsilon P_{ki}(1))^2\right),
 \qquad \varepsilon=2^{-b_*}.
\]
Indeed $|t|\le\varepsilon$ and $|U|^k\le2^{-b_*/12}$. After the finite scaling, the left of \eqref{spec} contains $G\log Z$ less the stated local losses, plus the shared-column gains. As $\log Z\ge\log b-10^{-10}$ and $H=G-d$, take
\[
                      K=\Phi+A_\infty-J_0+10^{-10}G.
\]
Combining the denominator corrections on the first two rows with the expression for $\Phi$ in Section~\ref{fee} gives \eqref{inputrow}. The loss matrix is entrywise nonincreasing for $e\ge1$ by its two integral formulas.

\pagehead{Spectral fees}\label{fee}
For the normalization of \eqref{spec} we spell out $\Phi$ using \cite[\S\S4,7,10]{ASH} and \cite[\S3]{Ju}. In reciprocal frequency $s=1/z$, write each column as disjoint intervals $I=[l,r]$ of order $a_I$. Use $F(s)=s\log s$ with $F(0)=0$ and $\Gamma=\gamma+\log(2\pi)>2.415$. Within each column sum
\begin{align*}
 &\frac14\sum_I a_I^2\left[F(r)-F(l)-F(r-l)-\Gamma(r-l)\right]\\
 &+\frac14\sum_{I<J}\epsilon_{IJ}a_Ia_J\iint_{I\times J}\frac{ds\,dt}{|s-t|}
 +\frac18\sum_{I,J}a_Ia_J\iint_{I\times J}\frac{ds\,dt}{s+t}.
\end{align*}
Here $\epsilon_{IJ}=-1$ within one band and $+1$ across bands. The reflected sum is ordered including the diagonal. These factors follow by multiplying the independent-orders inequality by 2. There are $[E:\Q]/2$ automorphisms over each restriction to $F$ and half as many unordered reflected pairs. The diagonal uses the Gamma correction in $A_\Gamma$. All integrals are endpoint differences of $F$. For $I<J=[u,v]$ the first kernel gives
$F(v-l)-F(u-l)-F(v-r)+F(u-r)$.

For the finite fees put $\mathcal D=\log2+(\log3)/2$. For $k,l\in\{1,5\}$ let
\[
 T_{kl}(q)=\sum_{I\text{ in }k,\,J\text{ in }l}a_Ia_J\,|qI\cap J|/q .
\]
The different term and the equal-shift contacts between columns contribute
\[
 \frac{\mathcal D}4\sum_{k,I\text{ in }k} a_I^2 |I|
             +\frac{\mathcal D}2 T_{15}(1).
\]
At 2 and 3 the uniformizers $1+\sqrt3,\sqrt3$ have conjugate differences of normalized valuation 1 and $1/2$, respectively. For each $q=p^s\le12N+11$, $s\ge1$, add $\frac12\log p$ times
\[
 \begin{cases}
 \frac12\sum_{k,l}T_{kl}(q),&p=2,3,\\
 T_{11}(q)+T_{55}(q),&q\equiv\pm1\pmod{12},\\
 T_{15}(q)+T_{51}(q),&q\equiv\pm5\pmod{12}.
 \end{cases}
\]
The factor $1/2$ inside the first case is the inverse ramification index. Otherwise Frobenius preserves or exchanges the embeddings according to the displayed residues. These are all contacts in the relative frame.

\head{Change of variables.}
For a shift by $q$ the contact pairs $z$ with $z/q$. In reciprocal frequency this tests $s\in I$ and $qs\in J$, giving $|qI\cap J|/q$. An unequal-shift pair is ordered by its higher frequency, so both choices of which column is high can occur. At equal shift an unordered pair of different columns occurs just once. For unramified primes, the shift acts on $\zeta+\zeta^{-1}$ by taking $\zeta$ to $\zeta^q$, which gives the two residue classes of actions used above.

\pagehead{A fixed power improvement}\label{strong}
We now prove the exponent in Theorem~\ref{main}. With the same 19 intervals and the same integer witnesses we obtain
\[
                         \boxed{R_4(y)^{1000}> y^{1001}.}
\]
Set $k=1000$ and $\Delta=1/k$. Suppose that $R_4(y)^k\le y^{k+1}$.

\head{Elementary interval.}
For $7\le y\le 32000^3-3$ the factorization in Section~\ref{finite} gives
\[
 D_2(y)\ \ge\ \frac{\prod_iY_i}{6R_4(y)^2}\ >\
 \frac{y^{2-2/k}}{6}\ >\ y
\]
provided $7^{k-2}>6^k$, which is checked by integer arithmetic. For each of the six smaller starts and all 255 distinct hits, the supplied prime product $B$ satisfies $B^{1000}>y^{1001}$. Since $B\mid R_4(y)$, every hit is excluded.

\head{Spectral intervals.}
Replace $T-\log6$ on the right of \eqref{rad} by $(1+\Delta)T-\log6$. Only one coefficient in \eqref{cut} changes. The resulting bound is
\[
    (\sigma-\Delta\lambda)T\le C_*,\qquad
    T_\Delta=\frac{C_*}{\sigma-\Delta\lambda}.
\]
For $k=1000$ the certificate checks positive denominators and $T_\Delta<\log L$ throughout, including the tail. The table rounds $T_\Delta$ up and the margin $\log L-T_\Delta$ down, independently. The smallest margin exceeds $0.597$.

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}rrr@{\qquad\qquad}rrr@{}}\toprule
$g$ & $T_\Delta$ & Margin & $g$ & $T_\Delta$ & Margin\\\midrule
4 & 26.15 & 4.97 & 21 & 175.06 & 1.31 \\
5 & 39.00 & 0.61 & 25 & 203.46 & 2.30 \\
6 & 52.00 & 0.99 & 30 & 234.18 & 0.63 \\
7 & 63.47 & 0.68 & 36 & 269.32 & 3.83 \\
8 & 75.18 & 0.83 & 42 & 301.80 & 4.82 \\
9 & 83.56 & 0.59 & 50 & 350.63 & 7.09 \\
10 & 89.33 & 1.44 & 65 & 398.27 & 3.68 \\
13 & 98.54 & 1.90 & 90 & 454.91 & 20.45 \\
15 & 117.69 & 2.04 & Tail & 707.33 & 10.19 \\
18 & 148.88 & 2.40 &  & & \\
\bottomrule
\end{tabular}
\end{center}
The tail would require $T<707.324$, whereas its lower endpoint gives $T>717.52$. This rules out the final range and completes the proof of Theorem~\ref{main}. The stronger exponent uses the original search and the same prime witnesses.

\pagehead{Checking the certificate}\label{reproduce}
\head{Directed bounds.}
Run \texttt{python certificate.py}. The program uses fractions and integer bounds, with floating point confined to diagnostic printing. For $1\le x\le2$, put $t=(x-1)/(x+1)$ and sum $2\sum_{j=1,3,\ldots,49}t^j/j$. The tail is at most $2(1/3)^{51}/(51(1-1/9))$. At scale $10^{23}$ each power rounded down loses less than four units by induction using $t\le1/3$. Including division and the tail, 251 units suffice. Powers of 2 reduce other arguments to this range and inversion gives upper bounds. The check on $\Gamma$ uses the lower bound $H_{10000}-\log10001$ for Euler's constant and $2\pi>6.28318$.

For 2, the unique position divisible by 4 has valuation in a bin with lower endpoint in $2,3,4,12,24,60$. The other even entry has valuation 1. For 3 use $1,2,3,12,24,36$ at the unique middle multiple or at one endpoint, the other endpoint then having valuation 1. Count the case of two 1's only once. These 24 and 23 patterns cover all possibilities. Use lower endpoints for the local costs, which are constant or decreasing within each bin. Use upper endpoints for the clipped valuations in \eqref{cut}, clipped at $r$ also for the last infinite bins. The file \texttt{crosscheck.py} re-evaluates the estimates using a different polynomial expansion, exact contact intersections and high-precision decimal logarithms. This is a diagnostic, separate from the directed bounds.

\head{Reproducing the computation.}
Run the Python scripts in the accompanying \texttt{anc/} directory with Python 3.10 or later and assertions enabled. All use only the standard library. The command \texttt{python verify.py} checks the two sets of archived outputs, the independent counts of assignments, and the certificates in \texttt{primes.tsv} and \texttt{witnesses.tsv}. The original enumerations were written in C with GMP. To repeat them in portable Python, run \texttt{python recover.py --method crt} and \texttt{python recover.py --method cf}. Each run can be split by band and shard. A fresh run computes the answers before comparing them to the archived records. The small direct tests of the native implementations include the ranges through $250^3-3$ and $64^4-3$.

\head{Scope of formal checks.}
Lean~4 with Mathlib checked the prefix coverage, the elementary reduction, the implication for prime supports, and the deductions of the height and power bounds from the weighted inequality. The formalization takes the inequality proved in Sections~\ref{spectral}--\ref{fee} and the specification of the enumeration as premises. It does not formalize the spectral argument or run the native programs. The logs list axiom dependencies. The Lean and C sources are outside this deposit.

\par\noindent{\footnotesize\color{slate}AI-generated preprint. The spectral argument and the software await independent review.}
\end{document}